\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[textwidth=145mm,textheight=222mm,centering,headheight=16pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{22,47,76}
\definecolor{pine}{RGB}{0,92,81}
\hypersetup{pdftitle={Semidefinite lifts of mixed-unitary channels and adjoint representations},pdfsubject={Convex geometry, quantum channels and compact Lie groups},pdfauthor={},pdfcreator={LaTeX},colorlinks=true,citecolor=pine,linkcolor=ink,urlcolor=pine,bookmarksnumbered=true}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathrm O}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\UU}{\mathrm U}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\HH}{\mathbb H}
\newcommand{\Oc}{\mathbb O}
\newcommand{\g}{\mathfrak g}
\newcommand{\su}{\mathfrak{su}}
\newcommand{\so}{\mathfrak{so}}
\newcommand{\s}{\mathfrak s}
\newcommand{\M}{\mathcal M}
\newcommand{\A}{\mathcal A}
\newcommand{\Sym}{\mathbb S}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\eps}{\varepsilon}
\newcommand{\sprod}[2]{\langle #1,#2\rangle}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\vecop}{vec}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{16}{20}\selectfont\bfseries\color{ink}Semidefinite lifts of mixed-unitary channels\\[3pt] and adjoint representations\par}
\end{center}
\begin{abstract}
We prove that the convex set of mixed-unitary channels on complex
$n$ by $n$ matrices admits a finite semidefinite lift exactly for
$n\le 2$. The same threshold holds for mixtures of orthogonal
conjugations on all real matrices. In dimension three we construct
valid quadratic inequalities on the unitary group whose rescaled
limits force a Choi--Lam quartic to be a sum of squares if a lift
exists. The obstruction persists on every open patch of the group.

For a compact connected Lie group, the convex hull of its adjoint
operators admits a finite semidefinite lift exactly when each simple
ideal has rank one. The two remaining rank-two obstructions come
from sectional curvature in dimension five and fourth moments on a
complex projective line. For every tensor power of order at least
two the adjoint criterion reduces to commutativity. We also determine
the minimum lift orders in the finite cases for simultaneous
conjugations. For $k$ copies of a real two-dimensional orthogonal
matrix this order is $2(k+1)$.
\end{abstract}

\section{Introduction}\label{sec:intro}

A unitary transformation of a quantum system acts on a density
matrix by conjugation. Classical randomization of the transformation
gives a mixed-unitary channel. Fixing the size of the system leaves
a concrete convex set in a finite-dimensional vector space. We ask
whether membership in this set can be expressed by finitely many
linear matrix inequalities with auxiliary variables. The first
negative case occurs on a three-dimensional system. Even a lift
whose size is unrestricted in advance cannot represent that body.

\subsection{The channel bodies}

Let $\F$ be $\R$ or $\C$, and write $K_n(\R)=\OO(n)$ and
$K_n(\C)=\UU(n)$. Throughout, convexity and lifts are over the
reals, including when the matrices are complex. For $U\in K_n(\F)$
let $C_U$ act on $M_n(\F)$ by $C_U(X)=UXU^*$. Put
\[
 \M_{n,k}(\F)=\conv\{ C_U^{\otimes k}: U\in K_n(\F)\},
 \qquad \M_n(\F)=\M_{n,1}(\F).
\]
We use $n,k\ge 1$. Under the usual identification with matrices
of size $n^k$, the generator acts by conjugation by $U^{\otimes k}$.
The same random $U$ acts in all slots. In the real setting we retain
the action on skew-symmetric as well as symmetric matrices.

Write $\Sym^r$ for the real symmetric $r$ by $r$ matrices and
$\Sym^r_+$ for their positive semidefinite cone. For a nonempty
convex set $K$, denote by $\lambda(K)$ the least positive $r$ for
which
\begin{equation}\label{eq:lift}
 K=T\{Z\in\Sym^r_+:\mathcal B Z=b\}
\end{equation}
with linear $\mathcal B$ and affine $T$. Write $\lambda(K)=\infty$
if no such $r$ exists. This measures the size of one real matrix.
A list of positive semidefinite constraints may be placed along the
diagonal of one matrix, with its off-diagonal blocks constrained to
zero. Hermitian constraints can be written with real symmetric
blocks. We shall always specify the field of the channel, keeping
the size convention in \eqref{eq:lift} fixed.

\begin{thm}[Simultaneous conjugations]\label{th:main}
The values of $\lambda(\M_{n,k}(\F))$ are as follows.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
 & $n=1$ & $n=2$ & $n\ge 3$\\
\midrule
Complex, $k=1$ & $1$ & $4$ & $\infty$\\
Complex, $k\ge 2$ & $1$ & $\infty$ & $\infty$\\
Real, $k\ge 1$ & $1$ & $2(k+1)$ & $\infty$\\
\bottomrule
\end{tabular}
\end{center}
\end{thm}

For one copy, the transition at three has a local explanation.
The coordinates of a channel are quadratic in the entries of $U$.
Some of their real linear combinations vanish to order four along
the real rotations through the identity. A smaller family vanishes
to order three. By coupling these terms at a variable scale, we can
produce the polynomial
\begin{equation}\label{eq:Q}
 Q(x,y,z)=1+x^2y^2+y^2z^2+z^2x^2-4xyz.
\end{equation}
It is nonnegative but is not a sum of squares. The difficult
direction in this argument is to construct inequalities valid on
\emph{all} complex unitaries, even though the desired limit uses
only real rotations.

\subsection{Adjoint operators}

Let $G$ be a compact connected Lie group with real Lie algebra
$\g$. Denote by $\Ad(g)$ the differential of conjugation by $g$
at the identity. Put
\[
 \A_k(G)=\conv\{\Ad(g)^{\otimes k}:g\in G\}
 \subseteq\End_{\R}(\g^{\otimes k}).
\]
In particular $\A_1(G)$ consists of averages of adjoint
\emph{operators}. Acting on one fixed vector of $\g$ would give
a different convex body.

\begin{thm}[Adjoint representations]\label{th:adj}
A finite semidefinite lift of $\A_1(G)$ exists if and only if
\[
 \g\simeq \R^a\oplus\su(2)^{\oplus b}
 \qquad(a,b\ge 0).
\]
For each $k\ge 2$, a finite semidefinite lift of $\A_k(G)$ exists
if and only if $G$ is abelian.
\end{thm}

For example, both $\SO(3)$ and $\SO(5)$ have spectrahedral
convex hulls in their defining representations
\cite{SPW}. In the adjoint representations the first group still
has a lift and the second does not. An exposed face in the second
case encodes the cone of curvature operators with nonnegative
sectional curvature. The nonexistence theorem of Bettiol, Kummer
and Mendes \cite[Theorem A]{BKM} then applies.

\subsection{Locality and finite tests}

There is another way to see the strength of the obstruction.
Suppose one asks for a semidefinite set that contains just the
generators in a small open patch around a given unitary and
satisfies all valid inequalities of the full body. We prove that
even this task is impossible in dimension at least three. In
dimension three only one explicitly specified family of inequalities
and its translates are needed.

Consequently one can choose finite lists of channels in an
arbitrarily small patch and finite lists of inequalities whose
nonnegative evaluation matrices have arbitrarily large positive
semidefinite rank. Their ordinary ranks are bounded independently
of both list lengths. We prove this in Section~\ref{sec:slacks}
by a compactness argument and derive a consequence for approximation
by lifts of fixed size. No rate of divergence is asserted.

\subsection{Plan of the proof}

Section~\ref{sec:related} explains the relation with channel
detection, convex representations and sums of squares.
Section~\ref{sec:local} proves the local obstruction in the form
needed here. Sections~\ref{sec:three} and \ref{sec:patch} establish
the negative part of the one-copy classification.
Section~\ref{sec:two} handles dimension two and completes
Theorem~\ref{th:main}. Sections~\ref{sec:roots}--\ref{sec:exceptional}
treat the three types of rank-two compact simple algebras.
Section~\ref{sec:powers} completes Theorem~\ref{th:adj}.
The last section gives the finite tests and approximation results.

\section{Related results and distinctions}\label{sec:related}

\subsection{Positivity, marginal constraints and convex mixtures}

Fix the convention
\[
 \vecop(U)=\sum_{i,a=1}^n U_{ia}\,e_i\otimes e_a,
 \qquad J(U)=\vecop(U)\vecop(U)^*.
\]
For a generator, the $(i,j)$ entry of $C_U(E_{ab})$ equals
$U_{ia}\overline{U_{jb}}$. It follows that
\begin{equation}\label{eq:choi}
 C_U\longleftrightarrow J(U),\qquad
 J(U)_{ia,jb}=U_{ia}\overline{U_{jb}}
\end{equation}
is the restriction of a fixed linear rearrangement of coordinates.
This is the Choi representation with the output factor first
\cite{Jam,Choi,WatBook}. We will use the same notation for a mixed
channel and its convex combination of matrices $J(U)$ when the
choice of coordinates is explicit.

In particular, for $\F=\C$ the normalized generators $J(U)/n$ are
precisely the projectors onto maximally entangled unit vectors.
Indeed, the two partial traces of a projector on $\vecop(V)$ are
$VV^*$ and the transpose of $V^*V$. Both are $I/n$ exactly when
$\sqrt n V$ is unitary. The convex geometry of such local orbits is
studied in \cite{GIKM}. For $\F=\R$ we use the same coordinate
calculation, with the full real matrix algebra as domain. The
distinction between real and complex maps and their complexifications
is discussed in \cite{CDPR}.

Testing positivity of a Choi matrix and imposing the two marginal
equations gives the set of all bistochastic channels. The question
whether these constraints suffice for mixed unitarity is a quantum
version of Birkhoff's theorem. See Landau and Streater \cite{LS},
Ruskai, Szarek and Werner \cite{RSW}, and Mendl and Wolf \cite{MW}.
For clarity, one can see the limitation of this test already from
the antisymmetric projection. For $n\ge2$ the channel
\[
 X\longmapsto\frac{\tr(X) I-X\trans}{n-1}
\]
has Choi matrix $(I-F)/(n-1)$ where $F(a\otimes b)=b\otimes a$.
This is the antisymmetric Werner--Holevo channel \cite{WH}.
Its two partial traces equal $I$. If it were mixed unitary,
every summand in a decomposition into $J(U)$ would have range in
the antisymmetric subspace. This follows by testing a vector in
the kernel of the positive sum. Thus every such $U$ would be
skew-symmetric and would have zero determinant for odd $n$.
The example disproves sufficiency of the two marginal constraints
for odd $n\ge 3$. It leaves open the possibility of adding auxiliary
positive matrices. Theorem~\ref{th:main} rules out every finite
such representation.

Other aspects of mixed unitarity concern mixing with a depolarizing
channel \cite{Wat}, factorizability and dilations \cite{HM,HMas},
and Schur multipliers \cite{Harris}. The minimum number of unitaries
in a convex decomposition is the mixed-unitary rank
\cite{Girard}. Twirling by a compact group provides an important
class where that rank can be computed \cite{GL}. The body here
has finite dimension, so Carath\'eodory's theorem \cite{Bar}
uniformly bounds the length of some decomposition of each of
its points. The equations demanding that the summands be unitary
remain nonlinear. A bound on decomposition length alone gives no
lift of the form \eqref{eq:lift}.

Lee and Watrous \cite{LW} prove NP-hardness of mixed-unitary
detection by a reduction through unitary quadratic minimization.
Their input dimension is variable. A separate lift for each
dimension would carry no automatic uniformity, bit-size or
conditioning guarantee. Conversely, failure of a lift for a fixed
dimension does not preclude decision by real quantifier elimination
\cite{BCR}. Indeed one can use the finite decomposition length
bound just mentioned and introduce real variables for the weights
and matrix entries.

\subsection{Convex hulls of group actions}

The convex hull of an orbit of a compact linear group is called
an orbitope \cite{SSS}. For a representation $\rho$ on $W$, its
operator hull is the orbitope of $I$ in $\End(W)$ under left
multiplication by $\rho(g)$. The underlying representation on
$\End(W)$ is a sum of $\dim W$ copies of $W$. The joint information
in those copies matters. One may have a lift for every single
orbit in $W$ and fail to have one for the operator hull.

For the adjoint representation, orbits in the Lie algebra are
examples of polar orbits. Their convex geometry is studied in
\cite{BGH}. Spectrahedral representations are given in
\cite{Kobert,KS}. For fixed $x\in\g$ the evaluation map
$A\mapsto Ax$ sends $\A_1(G)$ onto exactly that polar orbitope.
The classification in Theorem~\ref{th:adj} concerns the set before
any such evaluation. It is sensitive even to whether two rotations
are sampled independently or with the same parameter. For
independent choices the hull of ordered pairs is simply a product.
A simultaneous tensor square instead records products of entries
evaluated at one group element.

\subsection{Lifts and local sums of squares}

The relation between cone lifts and factorizations of slack
operators was developed by Gouveia, Parrilo and Thomas \cite{GPT}.
The literature includes finite positive semidefinite rank
\cite{FGPRT}, dimension and face bounds \cite{GRT,Sau},
lower bounds from algebraic boundaries \cite{FSE}, and lifts
respecting group symmetries \cite{FSP}. See \cite{Survey} for
an overview. We place no symmetry requirement on a lifted
description. The use of translations below is on the original
body and on its inequalities.

The difference between nonnegative polynomials and sums of squares
is classical \cite{Hilbert,CL}. On projective varieties the
coincidence for quadratic forms admits a characterization in
terms of minimal degree \cite{BSV}. The failure of a polynomial
to be a sum of squares in one chosen parametrization does not by
itself exclude all semidefinite lifts. A putative lift supplies
functions whose regularity and degree need to be controlled.
Scheiderer's work on spectrahedral shadows \cite{Sch} and Fawzi's
nonrepresentability theorem for separable states \cite{Faw}
show how local arguments can overcome this difficulty. Polynomial
moments and entanglement also meet in \cite{BB}. Here the
projectors onto maximally entangled vectors form the generating
set, whereas separable states are generated by product vectors.

Our version of the local argument uses smooth functions on a
relatively open patch obtained by choosing lifts of minimum norm.
After boundedness of a family of Gram matrices is established, an
ordinary Taylor expansion suffices. We give the details since we
will use it at two different orders, and also for intermediate
sets which need not have any symmetry. For the positive results
in dimension two, the relevant moment problems involve binary
forms. Questions of matrix size for polynomial cones and for
monomial curves are treated in \cite{Av,AS}. Our lower bounds
count the total order of a single block, even when a construction
naturally splits into two smaller blocks.

\section{Local obstructions from a hypothetical lift}\label{sec:local}

In this section $\langle A,B\rangle=\tr(AB)$ on real symmetric
matrices. All the arguments take place in finite-dimensional real
vector spaces. We call a set admitting \eqref{eq:lift} a
spectrahedral shadow. We allow a shadow to have empty interior in
the given ambient space.

\subsection{Restriction and duality}

If $K$ has a lift, then so do its affine images and its intersections
with affine subspaces whenever these are nonempty. In the latter
case one adds linear equations on $T(Z)$ in \eqref{eq:lift}. If
an affine functional on a compact set $S$ has maximum $m$, the
corresponding exposed face of $\conv S$ is the convex hull of the
points of $S$ attaining $m$. This follows term by term in any
finite convex combination. We may repeat these operations, including
taking an exposed face inside a previous face. No assertion that
the final set is exposed in the original body is necessary.

\begin{lem}[Dual certificates]\label{lem:dual}
Let $K$ be nonempty with a lift of order $r$. One can choose a
lift of order at most $r$ having a positive definite feasible
matrix. With this choice, for each affine $f$ nonnegative on $K$
there exist $c\ge 0$ and $D\succeq 0$ such that
\[
 f(T(Z))=c+\sprod{D}{Z}\qquad(\mathcal B Z=b).
\]
Moreover, the set of affine functionals nonnegative on $K$ itself
admits a finite semidefinite lift.
\end{lem}

\begin{proof}
Choose a feasible $Z_0$ of maximum rank. The kernel of the
midpoint of two positive semidefinite matrices is the intersection
of their kernels. It follows that every feasible $Z$ vanishes on
$\ker Z_0$. Restrict the variables to the range of $Z_0$, using an
orthonormal basis of that subspace. If its dimension is zero the
image is a point, for which one may use the constraint $Z=[1]$.

Write $f(T(Z))=\alpha+\langle H,Z\rangle$. Minimization over the
feasible matrices has finite infimum since the objective is
nonnegative and a feasible point exists. Strict primal feasibility
gives dual attainment and equality of optimal values
\cite{VB,BV}. For an optimal dual vector $y$ this says
\[
 D=H-\mathcal B^*y\succeq0,\qquad
 c=\alpha+\langle b,y\rangle\ge0.
\]
Substitution gives the identity. Conversely any $y$ meeting these
two inequalities certifies nonnegativity. The inequalities are
linear matrix inequalities jointly in $y$ and the coefficients of
$f$. Free scalar variables, if needed in \eqref{eq:lift}, are
differences of two nonnegative variables. This proves the last
claim.
\end{proof}

\subsection{A single space of smooth functions}

Let $M$ be a nonempty smooth semialgebraic manifold and
$J:M\to E$ a smooth semialgebraic map into a real vector space.
It suffices for the next lemma that the images of a nonempty open
semialgebraic part of $M$ lie in a shadow. By restriction we
take that part to be $M$.

\begin{lem}\label{lem:sos}
Suppose $J(M)\subseteq K$ for a spectrahedral shadow $K$. For
each positive integer $a$ there are a nonempty open subset
$W\subseteq M$ and a fixed finite-dimensional space $V$ of
$C^a$ functions on $W$ such that
\[
 f(J(u))=\sum_{j=1}^{\dim V} v_j(u)^2,\qquad v_j\in V,\quad u\in W,
\]
for every affine $f$ nonnegative on $K$.
\end{lem}

\begin{proof}
Use the compressed lift of Lemma~\ref{lem:dual}. Over $J(u)$ the
set of feasible lifted matrices is closed, nonempty and convex.
There is a unique minimizer $Z(u)$ of the squared Frobenius norm,
by coercivity and strict convexity. The condition defining this
choice is a first-order formula over the real field, since it
compares its norm to that of every other feasible matrix over
$J(u)$. Positive semidefiniteness is semialgebraic by the principal
minors criterion. Real quantifier elimination makes the graph of
$Z$ semialgebraic. The same holds for the unique positive
semidefinite square root $B(u)$ of $Z(u)$ by the polynomial
equation $B^2=Z$.

Semialgebraic smooth stratification \cite{BCR} gives a nonempty
relatively open patch $W$ where the entries of $B$ are $C^a$.
For instance, partition the domain into finitely many smooth
pieces of regularity for the entries and take an open part of a
piece of full dimension. No smoothness of the square root at
arbitrary matrices of deficient rank is used.

Let $V$ be the real span on $W$ of the entries of $B$ and the
constant one. The formula of Lemma~\ref{lem:dual} writes
$f\circ J$ as $c+\|D^{1/2}B\|_F^2$. Each entry in this squared
norm belongs to $V$. In any basis of $V$ the sum is a positive
semidefinite Gram form and thus needs at most $\dim V$ squares.
\end{proof}

\begin{lem}[Uniform coefficients]\label{lem:gram}
Let $\phi=(\phi_1,\ldots,\phi_m)\trans$ be a basis column of
linearly independent functions on $W$. If $G_i\succeq0$ and
$\phi(u)\trans G_i\phi(u)$ is bounded in $i$ for every $u\in W$,
then the matrices $G_i$ are bounded.
\end{lem}

\begin{proof}
The vectors $\phi(u)$ span $\R^m$, since an annihilator would
give a linear dependence. Pick $m$ evaluations spanning this
space and let $L$ be the sum of their outer products. Then
$L\succeq\delta I$ for some $\delta>0$. The sum of the corresponding
function values equals $\tr(G_i L)\ge\delta\tr(G_i)$. A trace
bound controls the norm of a positive semidefinite matrix.
\end{proof}

\begin{cor}\label{cor:closed}
In the space of real polynomials of degree at most $2d$ in a fixed
number of variables, the cone of sums of squares of polynomials of
degree at most $d$ is closed.
\end{cor}

\begin{proof}
Use the monomial column through degree $d$ on an open ball in
Lemma~\ref{lem:gram}. A coefficientwise convergent sequence has
bounded values at the chosen evaluations. A subsequence of its
Gram matrices converges to a positive semidefinite Gram matrix for
the limit.
\end{proof}

\subsection{Blowing up an inequality at a regular point}

\begin{prop}[Local limit test]\label{prop:local}
Suppose $J(M)\subseteq K$ as in Lemma~\ref{lem:sos}. Fix $d\ge1$.
There is a nonempty open $W\subseteq M$ with the following
property. Take any smooth map $\gamma$ from a neighborhood of
$0\in\R^l$ into $M$ with $\gamma(0)\in W$. Let $f_t$ be affine
functionals nonnegative on $K$, with bounded coefficients as
$t\downarrow0$. If
\begin{equation}\label{eq:limit}
 t^{-2d} f_t\big(J(\gamma(tv))\big)\longrightarrow P(v)
\end{equation}
uniformly for $|v|\le1$, with $P$ a polynomial, then $P$ is a sum
of squares of polynomials of degree at most $d$.
\end{prop}

\begin{proof}
Apply Lemma~\ref{lem:sos} with $a=d+1$. In its fixed basis $\phi$
write $f_t\circ J=\phi\trans G_t\phi$. Boundedness of the affine
coefficients implies boundedness at each fixed evaluation. By
Lemma~\ref{lem:gram}, $G_t$ and $G_t^{1/2}$ stay bounded. Write
$u_t=G_t^{1/2}\phi$. Taylor expansion of the \emph{fixed}
functions $\phi_j\circ\gamma$ gives a vector polynomial $p_t$
of degree at most $d$ such that
\[
 t^{-d}u_t(\gamma(tv))=p_t(v)+O(t)
\]
uniformly for $|v|\le 1$. The coefficients of $p_t$ need not
appear bounded in the Taylor formula because of $t^{-d}$.
But the sum of squares of the left side is uniformly bounded by
\eqref{eq:limit}. Every coordinate of $p_t$ is consequently
uniformly bounded on the ball. Equivalence of norms on the space
of polynomials of bounded degree bounds all coefficients.

Along a sequence tending to zero pass to a common convergent
subsequence of those coefficients. Equation~\eqref{eq:limit}
expresses $P$ on the ball as the sum of squares of the limit
coordinates. Polynomial identity extends this expression to all
of $\R^l$.
\end{proof}

The order of the choices in Proposition~\ref{prop:local} is
important. The open patch is fixed before the functionals are
chosen. If the allowed inequalities include all of their left
translates on a group, we may start the testing curve at any
point of that patch. Neither equivariance of a lift nor a lifting
map regular at a previously specified point is required.

\section{A quadratic inequality on the unitary group}\label{sec:three}

We now work in dimension three. All norms on matrices in this
section are Frobenius norms. For a square matrix $L$ of order three
write $L_0=L-\frac13\tr(L)I$. Decompose
\begin{equation}\label{eq:split}
 A=\tfrac12(U-U\trans),\qquad
 D=\tfrac12(U+U\trans)-\tfrac13\tr(U)I.
\end{equation}
The transpose in \eqref{eq:split} has no conjugation. Both
projections are complex linear. The distinction from the
skew-Hermitian decomposition is essential.

\subsection{Choice of the coefficients}

For $\eta,t>0$ define
\begin{equation}\label{eq:aff}
 \begin{split}
 f_{\eta,t}(J(U))={}&4\sum_{i<j}|D_{ij}|^2+\eta\|D\|^2\\
 &-8t\operatorname{Re}(A_{32}\overline{D_{23}})+t^4.
 \end{split}
\end{equation}
The right side is an affine functional of $J(U)$ by
\eqref{eq:choi}. Indeed each product of a linear function of
entries of $U$ with the conjugate of another is a linear
combination of entries of $J(U)$. Taking real parts gives a
real linear functional. The coefficients are bounded as $t$
tends to zero for each fixed $\eta$. Multiplying $U$ by a scalar
of absolute value one leaves \eqref{eq:aff} unchanged.

For $v=(x,y,z)\trans\in\R^3$ let
\[
 K(v)=
 \begin{pmatrix}0&-z&y\\z&0&-x\\-y&x&0\end{pmatrix}.
\]
The square of this cross-product matrix is $vv\trans-|v|^2I$.
At $U=\exp(tK(v))$ the skew part begins with $tK(v)$ and the
symmetric traceless part begins with $t^2(vv\trans)_0/2$.
In particular $A_{32}$ begins with $tx$ and $D_{23}$ begins
with $t^2yz/2$. The factor $-8t$ in \eqref{eq:aff} gives precisely
the term $-4t^4xyz$. Moreover
\begin{equation}\label{eq:v0}
 \|(vv\trans)_0\|^2=\tfrac23|v|^4.
\end{equation}
Thus on every bounded set of real $v$ we have uniform convergence
\begin{equation}\label{eq:realtest}
 t^{-4} f_{\eta,t}(J(\exp(tK(v))))
 \longrightarrow Q(v)+\frac{\eta}{6}|v|^4 .
\end{equation}
We next show that the functional producing this limit is valid
globally.

\subsection{Where negativity could occur}

\begin{lem}\label{lem:scalar}
For $U\in\UU(3)$ the equation $D=0$ holds exactly at scalar
unitaries.
\end{lem}
\begin{proof}
Write $U=cI+A$ when $D=0$. An odd-dimensional skew-symmetric
matrix over $\C$ has determinant zero. A nonzero vector in the
kernel of $A$ is an eigenvector of $U$ with eigenvalue $c$, so
$|c|=1$. Since $\tr A=0$,
\[
 3=\|U\|^2=3|c|^2+\|A\|^2.
\]
Thus $A=0$. The converse follows from the definition.
\end{proof}

Near the scalar circle we may discard a scalar phase and use
\begin{equation}\label{eq:chart}
 U=\exp(K(v)+iH),\qquad H=H\trans\in M_3(\R),\quad\tr H=0.
\end{equation}
Indeed near the identity the logarithm of a unitary is
skew-Hermitian, by unitary diagonalization with the small branch of
the argument. Its real part is real skew-symmetric, and its
imaginary part is real symmetric. The scalar part of the latter
commutes with both. For a sequence converging to a scalar unitary,
first divide by that scalar and then remove the scalar from the
logarithm. We may take $v,H$ tending to zero.

\begin{lem}[Anisotropic estimate]\label{lem:estimate}
In \eqref{eq:chart}, as $(v,H)\to(0,0)$,
\[
 D=iH+\tfrac12(vv\trans)_0+o(\|H\|+|v|^2).
\]
In a fixed small neighborhood there are constants $a,b>0$ with
\begin{equation}\label{eq:bounds}
 \|D\|\ge a(\|H\|+|v|^2),\qquad \|A\|\le b|v|.
\end{equation}
\end{lem}

\begin{proof}
Put $K=K(v)$. The quadratic part of the exponential is
\[
 \tfrac12(K^2-H^2)+\tfrac i2(KH+HK).
\]
Transposition negates $KH+HK$. The term in $H^2$ is
$O(\|H\|^2)$, and the remaining terms of the exponential are
$O((|v|+\|H\|)^3)$. Dividing both bounds by $\|H\|+|v|^2$
gives quantities tending to zero. The asserted expansion follows.
The two leading terms are orthogonal in the real Euclidean metric
on complex matrices. The squared norm of their sum equals
$\|H\|^2+|v|^4/6$ by \eqref{eq:v0}. This proves the first
inequality after shrinking the neighborhood. For the second, $A$
vanishes for $v=0$ at every fixed $H$ since $\exp(iH)$ is
symmetric. Use the bounded derivative with respect to $v$ on a
closed coordinate ball.
\end{proof}

\subsection{Global validity}

\begin{prop}\label{prop:valid}
For each $\eta>0$ there is $t_\eta>0$ such that
$f_{\eta,t}(J(U))>0$ for all $U\in\UU(3)$ and $0<t<t_\eta$.
\end{prop}

\begin{proof}
Otherwise there are $t\downarrow0$ along a sequence and
corresponding unitaries with nonpositive value. The term $t^4$
shows that $\|D\|>0$ and
\[
 \eta\|D\|<8t\|A\|.
\]
By compactness, take a subsequence converging to a unitary with
$D=0$. By Lemma~\ref{lem:scalar} and phase invariance we may use
\eqref{eq:chart}. From \eqref{eq:bounds},
\[
 \eta a(\|H\|+|v|^2)<8bt|v|.
\]
In particular $v\ne0$, $|v|=O_\eta(t)$ and $\|H\|=O_\eta(t^2)$.
After a further subsequence write
$v/t\to w=(x,y,z)\trans$ and $H/t^2\to B$. Then
\[
 A/t\longrightarrow K(w),\qquad
 D/t^2\longrightarrow iB+\tfrac12(ww\trans)_0.
\]
The imaginary summand makes no contribution to the real part of
the limiting cross term in \eqref{eq:aff}. Consequently the
scaled values have limit
\begin{equation}\label{eq:positive}
 Q(w)+4\sum_{i<j}B_{ij}^2+\eta\bigl(\|B\|^2+|w|^4/6\bigr).
\end{equation}
The arithmetic-geometric mean inequality applied to
$1,x^2y^2,y^2z^2,z^2x^2$ gives a sum at least $4|xyz|$,
so $Q$ is nonnegative. If $w\ne0$ the last term of
\eqref{eq:positive} is strictly positive. If $w=0$, the constant
term is one. Both alternatives contradict nonpositivity.
\end{proof}

The order of small quantities here cannot be reversed in the
argument. We pick a fixed $\eta>0$ first. The neighborhood in $t$
may shrink as $\eta$ decreases. No uniform claim about $t_\eta$
will be needed.

\subsection{The limiting polynomial}

\begin{lem}\label{lem:quartic}
For all sufficiently small $\eta>0$, the polynomial
$Q(v)+\eta |v|^4/6$ is not a sum of squares of real polynomials.
\end{lem}
\begin{proof}
The homogeneous form underlying \eqref{eq:Q} is the Choi--Lam
quartic \cite{CL}
\[
 F(x,y,z,h)=h^4+x^2y^2+y^2z^2+z^2x^2-4xyzh.
\]
If $Q$ is a sum of squares, every squared polynomial has degree
at most two. Indeed, the sum of the squares of the highest-degree
parts cannot vanish identically unless each such part vanishes.
Homogenizing with $h$ gives an expression for $F$ by squares of
homogeneous quadratics. The absence of $x^4,y^4,z^4$ successively
excludes $x^2,y^2,z^2$ in every quadratic. Now the missing
$x^2h^2,y^2h^2,z^2h^2$ exclude $xh,yh,zh$. The remaining monomials
cannot produce $xyzh$, a contradiction. The result follows by
closedness in Corollary~\ref{cor:closed}.
\end{proof}

\section{The local and global channel obstructions}\label{sec:patch}

In the following statement the topology on the parameter group is
its ordinary matrix topology. The intermediate set need not be a
convex hull of a restricted group orbit.

\begin{thm}[Patch obstruction]\label{th:patch}
Let $n\ge3$ and $\F\in\{\R,\C\}$. If $\Omega$ is a nonempty
relatively open subset of $K_n(\F)$, then no spectrahedral shadow
$L$ satisfies
\begin{equation}\label{eq:sandwich}
 \{J(U):U\in\Omega\}\ \subseteq\ L\
 \subseteq\ \conv\{J(U):U\in K_n(\F)\}.
\end{equation}
\end{thm}

\begin{proof}
First let $n=3$. Replace $\Omega$ by its intersection with a
sufficiently small open ball centered at one of its points and
contained in $\Omega$ relative to the group. This supplies a
nonempty semialgebraic open patch for Proposition~\ref{prop:local},
since both matrix groups are smooth real algebraic manifolds. Apply
the proposition with $d=2$ to the map $J$ and a hypothetical $L$.
Pick $U_0$ in the resulting regular patch.

For $W\in K_3(\F)$ denote by $T_W$ the linear isometry of Choi
coordinates induced by $U\mapsto WU$, namely conjugation by
$W\otimes I$. Fix $\eta>0$ as in Lemma~\ref{lem:quartic}.
The functionals
\[
 Y\longmapsto f_{\eta,t}(T_{U_0^*}Y)
\]
are nonnegative on the full body for $0<t<t_\eta$ by
Proposition~\ref{prop:valid}. They are therefore nonnegative on
$L$, regardless of whether $T_{U_0^*}$ preserves $L$. The test map
$\gamma(v)=U_0\exp K(v)$ stays in the patch for small $v$. Its
scaled limit is exactly \eqref{eq:realtest}. Proposition~\ref{prop:local}
now contradicts Lemma~\ref{lem:quartic}. For $\F=\R$ both $U_0$
and the test map are real, and we simply restrict the same
functionals to real coordinates.

For $n>3$, by a left translation arrange that $\Omega$ contains
$I$. Split the indices into sets of sizes $3$ and $n-3$. The sum
of the squared absolute values of the entries of $U$ in the two
off-diagonal blocks is a nonnegative linear functional of $J(U)$.
Its zero face consists precisely of convex combinations of the
points $J(V\oplus W)$ with $V\in K_3(\F)$ and $W\in K_{n-3}(\F)$.
Intersect $L$ with the zero hyperplane of this functional, and
take the principal submatrix with row and column labels $(i,a)$
satisfying $i,a\le3$. On generators in the face this gives $J(V)$.
The image of the section contains $J(V)$ for every $V$ near $I$
since $V\oplus I\in\Omega$ there. It is contained in the
three-dimensional channel body, contradicting the first case.
\end{proof}

\begin{rem}\label{rem:smaller}
In dimension three a smaller system of outer tests suffices. Fix
one sufficiently small $\eta$ and let
\[
 \mathcal L_\eta=
 \{ f_{\eta,t}\circ T_{W^*}: W\in K_3(\F),\ 0<t<\min(1,t_\eta)\}.
\]
The proof rules out any lifted set containing the generators in
$\Omega$ on which every member of $\mathcal L_\eta$ is nonnegative.
Only boundedness of the coefficients and positivity of the chosen
inequalities are used. In particular the outer intersection of
half-spaces need not be bounded.
\end{rem}

\begin{cor}\label{cor:noise}
For $n\ge3$ the convex hull of maximally entangled pure states in
$\C^n\otimes\C^n$ is not a spectrahedral shadow. For any fixed
channel $D$ and $0\le p<1$ the same failure holds for the set of
channels $(1-p)\Phi+pD$ with $\Phi\in\M_n(\C)$.
\end{cor}

\begin{proof}
The first claim uses \eqref{eq:choi} with division by $n$.
The second change of coordinates has an affine inverse on its
image. Apply Theorem~\ref{th:patch}.
\end{proof}

For example one may take $D$ completely depolarizing. The result
refers to the set obtained by applying this affine contraction
to all mixed-unitary channels. The inclusion of sufficiently
contracted bistochastic channels in the mixed-unitary set
\cite{Wat} concerns a different pair of sets. Inclusion of one
convex body in another does not transfer liftability in either
direction.

\section{Dimension two and simultaneous copies}\label{sec:two}

We compute the finite lift orders as well as prove existence. The
real case illustrates the role of keeping all matrix entries in
the definition of the channel. The two components of $\OO(2)$
can be separated in Choi coordinates.

\subsection{A face bound}

We first give the elementary lower bound used below. For more
general restrictions on lifts coming from faces see
\cite{GRT,Sau}.

\begin{lem}\label{lem:chain}
Suppose a compact convex set $K$ contains at least two points and
there is a chain of nonempty faces
\[
 F_1\subsetneq F_2\subsetneq\cdots\subsetneq F_m=K .
\]
Then $\lambda(K)\ge m$.
\end{lem}

\begin{proof}
Let $S$ be the feasible slice of a lift of order $r$. It cannot
contain zero. Otherwise $S$ would be a cone and boundedness would
force its affine image to be a point. The inverse images of the
faces under the map $S\to K$ give a strict chain of nonempty
faces of $S$. For each such face choose a feasible matrix of
largest rank in it. Its range contains the ranges of every matrix
in that face by the midpoint argument of Lemma~\ref{lem:dual}.

If $Z$ is this matrix and $Y\in S$ has range contained in its
range, then $(1+\eps)Z-\eps Y$ belongs to $S$ for all sufficiently
small positive $\eps$. Indeed $Z$ is positive definite on its
range and the affine constraints are preserved. As $Z$ is a
strict convex combination of that matrix and $Y$, the face
contains $Y$. Hence the ranges must increase strictly along the
chain. Their dimensions are integers from one to $r$.
\end{proof}

\subsection{Complex qubits}

On traceless Hermitian two-by-two matrices the action of $\SU(2)$
gives all rotations of Euclidean three-space. Here are the
coordinates explicitly. Identify the unit quaternions
$q=t+xi+yj+zk$ with $\SU(2)$ by
\[
 q\longmapsto
 \begin{pmatrix}t+ix&y+iz\\-y+iz&t-ix\end{pmatrix}.
\]
The imaginary quaternions correspond to traceless skew-Hermitian
matrices. Multiplication by the complex scalar $i$ identifies this
space with the traceless Hermitian matrices, preserving the action.
Writing $v=(x,y,z)\trans$, the map $w\mapsto qw\bar q$ on imaginary
quaternions has matrix
\begin{equation}\label{eq:rot}
 R(q)=(t^2-|v|^2)I+2vv\trans+2tK(v).
\end{equation}
This follows from the scalar product and cross product formula for
quaternion multiplication. With $t=\cos(\theta/2)$ and
$v=\sin(\theta/2)u$ for a unit $u$, \eqref{eq:rot} is the rotation
about $u$ through $\theta$. Every rotation has this form. Scalar
phases allow replacing $\UU(2)$ by $\SU(2)$ for conjugation.

The action on the identity is fixed, and Hermitian matrices span
all matrices over $\C$. It follows that $\M_2(\C)$ is affinely
isomorphic to $\conv\SO(3)$. More precisely it is affinely
isomorphic to
\[
 \{Z\in\Sym^4_+:\tr Z=1\}.
\]
Indeed \eqref{eq:rot} is linear in $qq\trans$ when $q$ denotes its
real coordinate column. Conversely $\tr R=4t^2-1$ recovers $t^2$,
the skew part recovers $tv$, and the symmetric part then recovers
$vv\trans$. All these recovery maps are affine and so apply to
convex combinations. The spectral theorem identifies the hull of
$qq\trans$ with the indicated trace slice. This is the quaternion
description of the rotation orbitope \cite{SPW}. Restricting the
range of $Z$ to the successive coordinate subspaces of dimensions
one through four gives four nested nonempty faces. Thus
Lemma~\ref{lem:chain} gives the matching lower bound four.

\subsection{Real binary moments}

For $k\ge1$ and $u=(s,t)\trans$ let
\[
 m_{2k}(u)=(s^{2k},s^{2k-1}t,\ldots,t^{2k})\trans,\qquad
 B_k=\conv\{m_{2k}(u):s^2+t^2=1\}.
\]
Pair a vector $y=(y_0,\ldots,y_{2k})$ with a homogeneous binary
form of degree $2k$ by pairing $y_j$ with the coefficient of
$s^{2k-j}t^j$. Put
\[
 H_k(y)=(y_{i+j})_{0\le i,j\le k},\qquad
 h_k(y)=\sum_{j=0}^k\binom{k}{j}y_{2j}.
\]

\begin{lem}\label{lem:binary}
The cone generated by $B_k$ is the set of $y$ such that
$H_k(y)\succeq0$. Its section by $h_k(y)=1$ is $B_k$.
\end{lem}

\begin{proof}
The form $(s^2+t^2)^k$ pairs to one on $B_k$, which is compact.
Hence its conical hull is closed. The dual cone consists of the
homogeneous binary forms nonnegative at every real pair. Each
such form is a sum of two squares of degree-$k$ forms. To see this,
factor over $\C$ and group nonreal linear factors with their
conjugates. Each real linear factor has even multiplicity, since
across a generic point of its zero line an odd power would change
sign. The remaining constant after extracting squares and conjugate
pairs is positive for a nonzero form. Thus the form is $a\bar a$
with $a$ a complex form of degree $k$, and the real and imaginary
parts give the required squares. The zero case is immediate.

For a real degree-$k$ form with coefficient column $c$, its square
pairs with $y$ to give $c\trans H_k(y)c$. Dualizing once more
proves the assertion, including the section by $h_k$.
\end{proof}

\subsection{The two orthogonal components}

Every member of $\OO(2)$ can be written in exactly one of the two
forms
\[
 U_+(s,t)=\begin{pmatrix}s&-t\\t&s\end{pmatrix},
 \qquad
 U_-(s,t)=\begin{pmatrix}s&t\\t&-s\end{pmatrix},
 \qquad s^2+t^2=1.
\]
The vectorizations for the two signs lie in mutually orthogonal
two-dimensional subspaces $W_+,W_-$ of $\R^4$. In fact the
two columns of each parametrizing linear map are orthogonal and
have norm $\sqrt 2$. In the tensor product of $k$ copies of
\eqref{eq:choi} we have the two blocks
\[
 J(U_\pm(s,t))^{\otimes k}
   =(\vecop(U_\pm)\vecop(U_\pm)\trans)^{\otimes k}
   \quad\text{on } W_\pm^{\otimes k}.
\]
Each entry is a binary form of degree $2k$. Conversely, applying
a fixed left inverse of the parametrizing map in every row and
column slot recovers $(uu\trans)^{\otimes k}$ on the corresponding
block. Every monomial of $m_{2k}(u)$ is one of its entries.
Projection to the block kills the opposite component. Thus
$\M_{2,k}(\R)$ is linearly identifiable on its span with
\begin{equation}\label{eq:join}
 \conv\big((B_k,0)\cup(0,B_k)\big).
\end{equation}

It follows from Lemma~\ref{lem:binary} that the exact constraints
in these coordinates are
\[
 H_k(y^+)\succeq0,\qquad H_k(y^-)\succeq0,\qquad
 h_k(y^+)+h_k(y^-)=1 .
\]
In particular a component of weight zero gives the zero vector.
Since the Hankel map is injective, the constraints amount to an
affine slice of a single positive semidefinite matrix of order
$2(k+1)$. This proves the upper bound.

For the lower bound choose $k$ distinct real projective directions
$u_1,\ldots,u_k$ with unit representatives. For $1\le j\le k$
the nonnegative form
\[
 (s^2+t^2)^{k-j}\prod_{a=1}^j\det[(s,t)\trans,u_a]^2
\]
exposes, at value zero, precisely the convex hull of the first
$j$ corresponding moment points in $B_k$. These faces increase
strictly, since each added point has positive value for the
preceding form. Write $F_1,\ldots,F_k$ for them and $F_{k+1}=B_k$.
In \eqref{eq:join} use first the $k+1$ faces $(F_j,0)$, then
the $k+1$ faces
\[
 \conv\big((B_k,0)\cup(0,F_j)\big)
 \qquad(1\le j\le k+1).
\]
For the first part, the first component is itself a face exposed
by zero weight on the second. For the second part extend the
exposing functional on the second component by zero on the first.
The inclusions are strict by restriction to each component.
Lemma~\ref{lem:chain} proves the exact order $2(k+1)$.

\subsection{Passing between numbers of copies}

There is a linear map taking each $C_U^{\otimes k}$ to $C_U$
for any $n$ and either field. Feed identity matrices into all
but one slot and take normalized traces of the corresponding
outputs. The map is onto the full one-copy body when extended to
the convex hull. Thus all $n\ge 3$ are excluded by
Theorem~\ref{th:patch}.

For complex dimension two and $k\ge 2$ keep two slots and restrict
each to the traceless Hermitian space. In real coordinates the
result is $R\otimes R$ for $R\in\SO(3)$. Under the identification
$x\otimes y\mapsto xy\trans$ this is conjugation by $R$ on
\emph{all} real three-by-three matrices. The orthogonal group in
odd dimension has the same conjugations as its rotation subgroup,
since $-R$ induces the same conjugation as $R$. Hence the image
body is $\M_3(\R)$, which has no lift. For $n=1$ all bodies are
points. Together with the preceding constructions this proves
Theorem~\ref{th:main}.

\begin{rem}
The two uses of dimension three above are complementary. For a
single complex three-dimensional conjugation, real rotations
provided test curves inside the unitary group. For two copies of
a complex two-dimensional conjugation, real rotations act on an
invariant subspace and yield an actual linear image. Merely
finding a nonliftable subset of a convex body would not justify
either conclusion.
\end{rem}

\section{From compact groups to rank two}\label{sec:roots}

We turn to $\A_1(G)$. The reductions in this section use compact
Lie theory. We recall the group-level details because finding a Lie
subalgebra of type $A_2$ in a larger algebra would not, by itself,
give a convex obstruction.

\subsection{Products and centers}

Fix an invariant positive definite inner product on $\g$, obtained
by averaging. By the structure theorem for compact Lie algebras
\cite{BtD,Knapp},
\begin{equation}\label{eq:ideals}
 \g=\mathfrak z\oplus\s_1\oplus\cdots\oplus\s_b
\end{equation}
is an orthogonal sum of its center and compact simple ideals. We
allow the center or the list of simple ideals to be empty.
Connectedness ensures that the action fixes each ideal even when
some are isomorphic. In fact, for $x=x_0+\sum_i x_i$ in this
decomposition,
\[
 \Ad(\exp x)=I_{\mathfrak z}\oplus
 \exp(\operatorname{ad} x_1)|_{\s_1}\oplus\cdots\oplus
 \exp(\operatorname{ad} x_b)|_{\s_b}.
\]
Every element of $G$ is a product of exponentials since the
subgroup generated by an identity neighborhood is open and its
cosets are open. Conversely exponentials supported in each ideal
act independently. Thus the adjoint image is the full block
product of the connected inner automorphism groups, with fixed
action on the center. In particular, changing the global form of
the connected group while keeping its Lie algebra cannot alter the
answer.

For sets $X_i$ in finite-dimensional real spaces,
\[
 \conv\left(\prod_i X_i\right)=\prod_i\conv X_i
\]
for finite products. For the nontrivial inclusion take convex
decompositions in each coordinate and multiply their weights.
Products of finitely many shadows admit block diagonal lifts, and
each factor of a nonempty lifted product is a projection.
Consequently $\A_1(G)$ has a lift precisely when all the simple
factors do.

\subsection{Types $A_1$ and $A_2$}

The compact simple algebra of rank one is $\su(2)$, with inner
group $\SO(3)$ in the coordinates of Section~\ref{sec:two}.
This proves liftability for every direct sum in
Theorem~\ref{th:adj}. It also gives an explicit order at most $4b$
for $b>0$ in \eqref{eq:ideals}. The central block can be added
by an affine map.

For each $n\ge2$ there is an affine isomorphism
\begin{equation}\label{eq:su}
 \A_1(\SU(n))\ \simeq\ \M_n(\C).
\end{equation}
To describe it, conjugation on $\su(n)$ extends by complex
linearity to the traceless complex matrices, since
\[
 \{X\in M_n(\C):\tr X=0\}=\su(n)\oplus i\su(n)
\]
as real vector spaces. Set the action on the scalar summand equal
to the identity. This extension is affine in the original operator
and restriction recovers it. For any unitary $U$ one can choose a
unit scalar $a$ with $a^n\det U=1$. Then $C_{aU}=C_U$. This
establishes \eqref{eq:su} on the generators and therefore on the
convex hulls. In particular the type $A_2$ adjoint body admits no
finite lift by Theorem~\ref{th:main}.

\subsection{The face of a torus centralizer}

For a compact Lie algebra let $\mathfrak t$ be the Lie algebra of
a maximal torus $T$. We use real roots on $\mathfrak t$, dividing
the imaginary roots there by $i$. Choose simple roots and a closed
positive Weyl chamber. We use the root-space decomposition,
classification by Dynkin diagrams, and generation of point
stabilizers in a closed chamber by reflections in its incident
walls \cite{BtD,Knapp,Hum}.

\begin{lem}\label{lem:centralizer}
For $h\in\mathfrak t$ in the closed chamber put
$G_h=\{g: \Ad(g)h=h\}$. Then $G_h$ is connected. If $\mathfrak l$
is the semisimple part of its Lie algebra, the adjoint body of
$G_h$ acting on $\mathfrak l$ is the linear image of the face
\[
 \{A\in\A_1(G):\sprod{Ah}{h}=\|h\|^2\}.
\]
The Dynkin diagram of $\mathfrak l$ consists of the nodes
corresponding to simple roots vanishing on $h$, with the edges
between them.
\end{lem}

\begin{proof}
The equality in the displayed formula holds on a generator exactly
when $\Ad(g)h=h$, since the group preserves the inner product.
Hence the face is generated by the corresponding operators.

For the connectedness assertion, $G_h$ centralizes the closure of
$\exp(\R h)$ and is exactly its centralizer. It contains $T$ in
its identity component. For $g\in G_h$ the torus $gTg^{-1}$ is
also contained in that component. Both tori are maximal there by
maximality in $G$. Conjugacy of maximal tori within the identity
component allows multiplication of $g$ on the left by an element
of $G_h^\circ$ to obtain an element of the normalizer of $T$.
Its Weyl element fixes $h$. It is a product of reflections in
simple roots vanishing on $h$, each represented by an element of
a connected rank-one root subgroup in $G_h^\circ$. Indeed the
infinitesimal root subgroup commutes with $h$ for such a root.
After removing those representatives we have an element of $T$.
This proves that $g\in G_h^\circ$.

The Lie algebra of $G_h$ is the kernel of $\operatorname{ad}h$.
Its complexification has the full Cartan subalgebra and exactly
the root spaces of roots vanishing on $h$. A positive root is a
nonnegative integral combination of simple roots. Its value on
$h$ can be zero only if its support uses vanishing simple roots.
These root spaces and their negatives give the asserted root
subsystem. Restricting each operator in the face to the derived
algebra gives all convex combinations of its connected inner
group by the product argument in \eqref{eq:ideals}. If desired,
restriction followed by orthogonal projection defines the same
linear map on the full ambient space of operators.
\end{proof}

Every connected Dynkin diagram of a compact simple algebra of
rank at least three has adjacent vertices joined by a single
edge. This follows immediately from the finite list, including
the longer chain in types $B$ and $C$ and the end edges in type
$F_4$. Choose such an edge. Since the simple roots of the
simple algebra are a basis of $\mathfrak t^*$, there is a point
$h$ at which these two roots vanish and all other simple roots
are one. The subdiagram is $A_2$, so Lemma~\ref{lem:centralizer}
and \eqref{eq:su} exclude the original adjoint body.

The other two simple rank-two diagrams are $B_2=C_2$ and $G_2$.
The preceding argument with one vanishing root would produce a
rank-one algebra and no contradiction. We use different faces
selected by minimizing the trace in the adjoint representation.

\section{Type \texorpdfstring{$B_2$}{B2} and sectional curvature}\label{sec:curvature}

We may take the compact group to be $\SO(5)$, since its Lie algebra
has type $B_2$. On $V=\R^5$ the assignment
\[
 u\wedge v\longmapsto uv\trans-vu\trans
\]
identifies $\bigwedge^2 V$ with $\so(5)$, intertwining the
exterior square with the adjoint action. Use the inner product
on $\bigwedge^2 V$ for which $e_i\wedge e_j$ with $i<j$ form an
orthonormal basis.

\subsection{The minimum of the trace}

Write the eigenvalues of $g\in\SO(5)$ in the form
$1,e^{\pm i\alpha},e^{\pm i\beta}$. Set $x=\cos\alpha$,
$y=\cos\beta$. Summing the ten unordered products of eigenvalues
gives
\[
 \tr(\textstyle\bigwedge^2 g)=2+2x+2y+4xy.
\]
The values at the corners $(1,1),(-1,1),(1,-1),(-1,-1)$ are
$10,-2,-2,2$. Bilinear interpolation expresses the trace as a
convex combination of these values, with weights
$(1\pm x)(1\pm y)/4$. To have value $-2$ requires both
$(1+x)(1+y)=0$ and $(1-x)(1-y)=0$. Thus equality occurs exactly
at the two opposite minimizing corners. Both correspond to the
same conjugacy class, consisting of the orthogonal involutions
$g=I-2P$ for rank-two orthogonal projectors $P$.

Let $w$ be either unit simple bivector of the plane of $P$, and
write $R_w=ww\trans$ in bivector coordinates. With
\[
 P^{[2]}(u\wedge v)=Pu\wedge v+u\wedge Pv
\]
one obtains
\begin{equation}\label{eq:exterior}
 T_P=\textstyle\bigwedge^2(I-2P)
       =I-2P^{[2]}+4R_w .
\end{equation}
Here $\bigwedge^2 P$ projects onto the one-dimensional exterior
square of the range of $P$. The notation $P^{[2]}$ instead
denotes the linear expression in $P$.

\subsection{Recovering the full bivector moment}

Define the contraction on operators on $\bigwedge^2 V$ by
\[
 \Ric(T)_{ij}=\sum_{\ell=1}^{5}
 \sprod{T(e_i\wedge e_\ell)}{e_j\wedge e_\ell}.
\]
The contraction is independent of the orthonormal basis in the
summed slot, and equivariant for orthogonal coordinate changes.
For a symmetric endomorphism $B$ of $V$ one has
\[
 \Ric(I)=4I,\qquad
 \Ric(B^{[2]})=3B+\tr(B)I .
\]
Indeed diagonalize $B$ and sum $b_i+b_\ell$ over $\ell\ne i$.
Also $\Ric(R_w)=P$, since for $w=e_1\wedge e_2$ exactly the
first two diagonal entries of the contraction are one. Thus
\begin{equation}\label{eq:ric}
 \Ric(T_P)=4I-2(3P+2I)+4P=-2P .
\end{equation}
Equations \eqref{eq:exterior} and \eqref{eq:ric} recover $R_w$
affinely from $T_P$. This last point is essential for mixtures.
Knowing only how to form a nonlinear projector from each generator
would not recover the corresponding moment on their convex hull.

\begin{prop}\label{prop:b2}
The trace-minimizing face of $\A_1(\SO(5))$ is affinely isomorphic
to
\[
 \mathcal R=\conv\{ww\trans:w\in\textstyle\bigwedge^2\R^5
            \text{ simple},\ \|w\|=1\}.
\]
In particular $\A_1(\SO(5))$ has no finite semidefinite lift.
\end{prop}

\begin{proof}
We have constructed one of the affine maps. The other uses
$P=\Ric(R_w)$ in \eqref{eq:exterior}. The maps are inverse on
the generators, hence on the two hulls.

Let $\mathcal C$ be the linear subspace of symmetric operators on
$\bigwedge^2 V$ satisfying the first Bianchi identity. With the
above convention it can be written
\[
 \sprod{B(u\wedge v)}{w\wedge z}
 +\sprod{B(v\wedge w)}{u\wedge z}
 +\sprod{B(w\wedge u)}{v\wedge z}=0
\]
for all $u,v,w,z$. The cone of algebraic curvature operators of
nonnegative sectional curvature is exactly
\[
 \{B\in\mathcal C: \tr(BR)\ge0\ \text{for every }R\in\mathcal R\}.
\]
Indeed its inequalities on unit simple bivectors are
$\langle Bw,w\rangle\ge0$, equal to the displayed inequalities
on the generators of $\mathcal R$. If $\mathcal R$ admitted a
lift, the cone would have one by Lemma~\ref{lem:dual}, with the
constant term set to zero and the indicated linear restrictions.
This contradicts \cite[Theorem A(1)]{BKM} with dimension five
and lower curvature bound zero.
\end{proof}

The use of dimension five here is substantive. In dimension four
the analogous curvature cone is a spectrahedral shadow by the
same theorem. The adjoint group in that dimension has two simple
rank-one factors, in agreement with the positive case already
proved.

\section{The exceptional group \texorpdfstring{$G_2$}{G2}}\label{sec:exceptional}

Here a natural subgroup is $\SU(3)$. The centralizer construction of
Section~\ref{sec:roots} cannot isolate that subgroup by fixing a Lie
algebra vector. We use two successive faces instead. The first
records involutions and the second fixes a vector in a different
representation. After restriction to the subgroup, we will need only
the conjugations by its nonidentity involutions.

\subsection{The minimum character face}

Write $G_2$ for the compact automorphism group of the octonions
$\Oc$ and $V$ for the seven-dimensional space of imaginary
octonions with its invariant inner product. We use the classical
facts that $G_2$ acts transitively on the unit sphere in $V$ and
that the stabilizer of a unit vector $e$ acts on $e^\perp$ as
$\SU(3)$ in its defining complex representation. See
\cite[Section 4.1]{Baez} and \cite[Theorem 2.5 and Lemma 2.6]{Gyenge}.
The complex structure on $e^\perp$ is left multiplication by $e$.
We regard $\g_2$ as a subalgebra of $\so(V)$.

\begin{lem}\label{lem:minchar}
The minimum of $\tr\Ad(g)$ on $G_2$ is $-2$. The minimizers form
a single conjugacy class. On $V$ each has the form $2P_E-I$,
where $P_E$ is the orthogonal projection onto a three-plane $E$.
\end{lem}

\begin{proof}
Every $g$ fixes a unit vector since $g\in\SO(V)$ and $\dim V$
is odd. For the moment choose such a vector depending on $g$.
The differential of the orbit map onto the sphere identifies
the quotient of $\g_2$ by the stabilizer algebra with the real
tangent space at the chosen point. This identification intertwines
the stabilizer actions. If $U\in\SU(3)$ represents $g$ in the
stabilizer and $z=\tr U$, the tangent action thus has real trace
$2\operatorname{Re}z$. On the stabilizer algebra the trace is
$|z|^2-1$, by complexification and removal of the scalars as in
\eqref{eq:su}. Adding the traces gives
\[
 \tr\Ad(g)=|z|^2-1+2\operatorname{Re}z=|1+z|^2-2.
\]
Equality with $-2$ occurs, for example, for
$\operatorname{diag}(1,-1,-1)$. The characteristic polynomial
of $U$ is $u^3-zu^2+\bar z u-1$, by unitarity and determinant
one. For $z=-1$ it factors as $(u-1)(u+1)^2$. All such matrices
are conjugate in $\SU(3)$ since a unitary diagonalizer may be
adjusted by a scalar. Transitivity moves any choice of the fixed
vector to any other. Finally, the fixed real line and the complex
one-eigenspace together give exactly three real dimensions.
\end{proof}

Let $F$ be the exposed face of $\A_1(G_2)$ at this minimum.
The plane $E$ in Lemma~\ref{lem:minchar} is a feature of the
seven-dimensional representation, whereas our data are points of
$\End(\g_2)$. A nonlinear extraction of eigenspaces would not
suffice for passing a lift to a new body.

\subsection{An affine recovery formula}

Give $\g_2$ the Frobenius inner product from $\End(V)$. Choose an
orthonormal basis $H_1,\ldots,H_{14}$ and define the affine map
\begin{equation}\label{eq:recover}
 \mathcal R(A)=
 \sum_{i,j=1}^{14}
 \left\langle H_i,\frac{I-A}{2}H_j\right\rangle H_i\trans H_j .
\end{equation}
On $F$ its values are symmetric operators on $V$.

\begin{prop}
At every minimizing generator $A=\Ad(g)$ one has
\[
 \mathcal R(A)=I+\tfrac13 P_E .
\]
\end{prop}

\begin{proof}
The operator $(I-A)/2$ is the orthogonal projection onto the
negative eigenspace of $A$. The space has dimension eight by
Lemma~\ref{lem:minchar} and $\dim\g_2=14$. Expanding an orthonormal
basis $D_1,\ldots,D_8$ of it in the $H_i$ gives
\[
 \mathcal R(A)=\sum_{\nu=1}^8 D_\nu\trans D_\nu.
\]
In particular the expression is equivariant under $G_2$.
Each $D_\nu$ anticommutes with $g$ on $V$ and is skew-symmetric.
Relative to $E\oplus E^\perp$ it therefore has the form
\[
 D_\nu=\begin{pmatrix}0&-B_\nu\trans\\ B_\nu&0\end{pmatrix}.
\]
The two diagonal blocks of $D_\nu\trans D_\nu$ have the same
trace, each equal to $1/2$. Thus $\mathcal R(A)$ is block diagonal
and the traces of its two blocks are both four.

To see that the blocks are scalar, use the model
$\Oc=\HH\oplus\HH\ell$ with multiplication
\[
 (a,b)(c,d)=(ac-\bar d b,da+b\bar c).
\]
The involution $(a,b)\mapsto(a,-b)$ is an automorphism with fixed
space $\operatorname{Im}\HH$ in $V$. It is a minimizer by the
stabilizer description in Lemma~\ref{lem:minchar}, so we can work
with it by conjugacy. For unit quaternions $p,q$ the transformations
\[
 (a,b)\longmapsto (pa\bar p,qb\bar p)
\]
commute with the involution and preserve multiplication. Indeed
the first component of the product of the images is
$p(ac-\bar d b)\bar p$, and the second is $q(da+b\bar c)\bar p$.
Their actions are transitive on the unit spheres in
$\operatorname{Im}\HH$ and $\HH\ell$ separately. Invariance of
$\mathcal R(A)$ makes its quadratic form constant on each sphere.
The eigenvalues are consequently $4/3$ and $4/4$, as claimed.
\end{proof}

Fix a single unit $e\in V$. Maximizing
$\sprod{\mathcal R(A)e}{e}$ on $F$ selects the convex hull of
precisely the minimizing generators that fix $e$. Indeed the
maximum is $4/3$ and equality requires $|P_E e|=1$. This is an
affine section of $F$. We do not need the section to be exposed in
the original body.

\subsection{Projector moments on a conic}

On the selected generators, restriction to the stabilizer algebra
and then \eqref{eq:su} give the conjugations by exactly the
matrices
\[
 U=2P-I,\qquad P=zz^*,\quad z\in\C^3,\quad |z|=1.
\]
Each such matrix has determinant one and trace $-1$. In particular,
using the entries of the Choi matrix, one can read off
\[
 U_{ia}=-\sum_j U_{ia}\overline{U_{jj}},
 \qquad U_{ia}U_{jb}=U_{ia}\overline{U_{bj}} .
\]
The second identity uses Hermitian symmetry. Expanding the entries
of $(U+I)^{\otimes2}/4$ now gives an affine map onto
\[
 K=\conv\{(zz^*)^{\otimes2}:z\in\C^3,\ |z|=1\}.
\]
Throughout this argument the formulas need only hold on generators.
For instance, applying the recovery of $P$ to a mixture and then
squaring could give the wrong second moment. The entrywise linear
formulas recover the desired moment on all mixtures.

The function $|2z_1z_3-z_2^2|^2$ is linear in the second projector
moment, as it is the squared modulus of a linear functional of
$z\otimes z$. Its minimum zero picks out a face parametrized by
\[
 z=(a^2,\sqrt2\,ab,b^2),\qquad |a|^2+|b|^2=1.
\]
In fact when $z_1\ne0$ take $a^2=z_1$ and $b=z_2/(\sqrt2\,a)$.
Otherwise $z_2=0$ and one can take $a=0$, $b^2=z_3$. Normalization
follows by expanding the norm. In the orthonormal symmetric basis
of $\C^2\otimes\C^2$ this $z$ is $q\otimes q$ for $q=(a,b)$.
Embedding the two symmetric factors isometrically gives the body
\begin{equation}\label{eq:four}
 K_4=\conv\{J_4(q):q\in\C^2,\ |q|=1\},\qquad J_4(q)=(qq^*)^{\otimes4}.
\end{equation}
A lift of $\A_1(G_2)$ would give a lift of $K_4$.

\subsection{The fourth moment obstruction}

The square of exponents that occurs here is related to the
downward closed supports in \cite[Theorem 2]{Faw}. We give a
direct argument on the normalized compact body. This also shows
how the same local test handles two different degrees.

\begin{lem}\label{lem:sextic}
The polynomial
\[
 H(x,y)=x^4y^2+y^4+x^2-3x^2y^2
\]
is nonnegative and is not a sum of squares of polynomials of
degree at most three.
\end{lem}

\begin{proof}
Apply the arithmetic-geometric mean inequality to the first three
terms. For a sum of squares, first set $y=0$. Each summand before
squaring must then be a multiple of $x$, by comparison of the
highest and lowest nonzero degrees. Setting $x=0$ likewise leaves
only multiples of $y^2$. Hence the only possible monomials in any
summand are
\[
 x,\quad y^2,\quad xy,\quad x^2y,\quad xy^2.
\]
The coefficient of $x^2y^4$ is the sum of the squares of all
$xy^2$ coefficients, and must vanish. With this monomial absent
the coefficient of $x^2y^2$ is a sum of squares as well. It
cannot equal $-3$.
\end{proof}

\begin{prop}\label{prop:g2}
Neither $K_4$ nor $\A_1(G_2)$ has a finite semidefinite lift.
\end{prop}

\begin{proof}
Suppose $K_4$ has a lift. Apply Proposition~\ref{prop:local} to
the unit sphere in $\C^2$ and $J_4$ with $d=3$. Choose a unitary
$V_0$ taking $(1,0)$ to a point of the resulting open set. The
coordinate change $q\mapsto V_0 q$ induces a linear automorphism
of $K_4$ by conjugation with $V_0^{\otimes4}$. We construct
functionals in the original coordinates, then compose them with
the inverse automorphism to test at the chosen point.

For fixed $\eps>0$ put $s=x+i\eps y$ and
$q(s)=(1,s)/\sqrt{1+|s|^2}$. Entries of $J_4(q(s))$ include every
function
\[
 \frac{s^i\bar s^j}{(1+|s|^2)^4},\qquad 0\le i,j\le4 .
\]
For $t>0$ take the real linear functional whose value here is
\begin{equation}\label{eq:sextest}
 \frac{(x^2+\eps^2y^2)^2 y^2+t^2(y^4-3x^2y^2)+t^4x^2}
 {(1+|s|^2)^4}.
\end{equation}
Indeed the degree-six term is $s^2\bar s^2 y^2$ and the others
have total degree at most four in $s,\bar s$. We may take the real
part of the resulting linear combination. The coefficients are
bounded for $0<t<1$ with $\eps$ fixed.

The numerator is at least $t^6 H(x/t,y/t)$, hence is nonnegative.
Every unit $q$ with nonzero first coordinate gives the same
projector as some $q(s)$. Continuity gives nonnegativity also
when the first coordinate vanishes. The functional is therefore
valid on the full body.

Test on $\gamma(x,y)=V_0 q(x+i\eps y)$ after the indicated inverse
change of coordinates. Replacing $(x,y)$ by $(tx,ty)$ in
\eqref{eq:sextest} and dividing by $t^6$ gives the uniform limit
on the unit ball
\[
 H_\eps=(x^2+\eps^2y^2)^2 y^2+y^4-3x^2y^2+x^2 .
\]
The proposition forces $H_\eps$ to be a sum of squares of
polynomials of degree at most three. Only now let $\eps$ decrease
to zero. Corollary~\ref{cor:closed} gives the same conclusion for
$H$, contradicting Lemma~\ref{lem:sextic}. This excludes the lift
in \eqref{eq:four} and, by the successive sections and images,
also excludes the original lift.
\end{proof}

\section{Tensor powers of adjoint groups}\label{sec:powers}

\subsection{Completion of the classification}

First take $k=1$. For simple ideals of rank at least two, the
centralizer in Lemma~\ref{lem:centralizer} leads to a simple
rank-two factor. The obstruction in type $A_2$ follows from
\eqref{eq:su} and Theorem~\ref{th:main}. Types $B_2$ and $G_2$
are excluded by Propositions~\ref{prop:b2} and \ref{prop:g2}.
Together with the product construction of Section~\ref{sec:roots}
this proves the first assertion of Theorem~\ref{th:adj}.

For higher tensor powers the adjoint representation may have no
fixed vector on a simple factor. We replace the insertion of a
fixed input in Section~\ref{sec:two} by an operation on two
adjacent slots.

\begin{lem}
Let $\s$ be a simple ideal of $\g$ and let $A$ be the restriction
of $\Ad(g)$ to $\s$. For every $k\ge j\ge1$ there is a linear map
independent of $g$ carrying $A^{\otimes k}$ to $A^{\otimes j}$.
\end{lem}

\begin{proof}
The bracket $B: \s\otimes\s\to\s$ is onto since
$[\s,\s]$ is a nonzero ideal. Choose any linear right inverse
$D: \s\to\s\otimes\s$. Bracket preservation gives
\[
 B(A\otimes A)D=ABD=A.
\]
Apply the linear map
\[
 X\longmapsto (B\otimes I)X(D\otimes I)
\]
with identity on the other $k-2$ slots. Iterating reduces the
number of slots as required. The right inverse itself need not
be equivariant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:adj} for $k\ge2$]
If $\g$ has a simple ideal, restrict all tensor factors to it.
This is a linear operation on the convex hull, and the group
induced on the ideal is its full connected adjoint group by
Section~\ref{sec:roots}. If the ideal has rank at least two,
reduce to one slot and use the first assertion. For rank one,
reduce to two slots and use the adjoint group $\SO(3)$. As in
Section~\ref{sec:two}, the resulting body is isomorphic to
$\M_3(\R)$, also impossible.

In the remaining case $\g$ is abelian. Its exponentials commute
and generate the connected group, so $G$ is abelian. Conversely
every abelian group acts trivially by conjugation and all the
bodies are points.
\end{proof}

\subsection{Another interpretation of the rank-one case}

The second power already contains every quartic moment of a
unit quaternion. Indeed let $R$ be the rotation associated with
$q\in\R^4$ as in \eqref{eq:rot}. The lemma recovers $R$ from
$R\otimes R$. Since $qq\trans$ depends affinely on $R$,
the entries of $(qq\trans)^{\otimes2}$ are affine combinations
of entries of $R\otimes R$, entries of $R$ and constants. Thus
the image is exactly the hull of $q^{\otimes4}$ for
$\|q\|=1$, after a fixed reordering of indices. Conversely each
entry of $R\otimes R$ is a homogeneous quartic on this sphere,
so the hulls are affinely isomorphic.

Its nonnegative linear functionals on the symmetric fourth
tensor space correspond exactly to nonnegative quaternary
quartics. Homogeneity extends the test on the unit sphere to
all of $\R^4$. A lift would therefore contradict
\cite[Corollary 4.25]{Sch} by Lemma~\ref{lem:dual}. This gives
an independent check on the real dimension-three conclusion.
For complex dimension three the embedding of the real rotations
alone cannot give this argument. One must still guarantee
positivity away from that subgroup as in Proposition~\ref{prop:valid}.
\section{Finite tests and approximation}\label{sec:slacks}

We turn the local obstruction into statements about finite
nonnegative matrices. The argument follows the factorization
viewpoint of \cite{GPT,FGPRT}. It is useful to allow a set of
points and a set of inequalities chosen independently, since the
patch and the family in Remark~\ref{rem:smaller} need not
determine each other.

\subsection{A uniform normalization}

The real positive semidefinite rank of a nonnegative matrix
$M=(m_{ij})$ is the least order $r$ for which
\[
 m_{ij}=\tr(A_iB_j),\qquad A_i,B_j\in\Sym^r_+ .
\]
For present purposes we only ask whether a factorization of
positive order at most $r$ exists. Zero blocks may always be
added. We give the compactness detail for passage from finite
matrices to families of arbitrary cardinality.

\begin{lem}\label{lem:normalize}
Let $0\le m_{ij}\le L$ for all entries in a finite matrix.
If it has a factorization of order $r$, it has one of that
order with
\[
 \tr A_i\le r,\qquad \tr B_j\le L .
\]
In particular, in each fixed matrix format the set of matrices
of positive semidefinite rank at most $r$ is closed.
\end{lem}

\begin{proof}
Compress all factors to the span of the ranges of the $A_i$.
This does not change any entry. Write $h$ for the dimension of
the span and assume $h>0$, the other case being immediate.
The average of the compressed $A_i$ is positive definite, since
any vector in its kernel belongs to the kernel of each $A_i$.
Choose $S$ of maximum determinant in their convex hull. It is
positive definite. Differentiating $\log\det$ along
$S+u(A_i-S)$ at $u=0$ from the right gives
\[
 \tr(S^{-1}A_i)-h\le0 .
\]
Replace the two families by
\[
 S^{-1/2}A_iS^{-1/2},\qquad S^{1/2}B_j S^{1/2}.
\]
Cyclicity of trace preserves each entry. The first traces are
bounded by $h$ and the second by $L$, because $\tr(SB_j)$ is a
convex combination of entries in column $j$. Pad back to order
$r$. Positive semidefinite matrices of bounded trace form a
compact set. For a convergent sequence of matrices use a common
entry bound and take a convergent subsequence of all the factors.
\end{proof}

The determinant argument controls the factors independently of
the number of rows and columns. This independence allows the
following use of compactness. For the finite closedness
statement see also \cite[Theorem 2.12]{FGPRT}.

\begin{prop}\label{prop:finite}
Let $X$ be a bounded nonempty subset of a finite-dimensional real
space and $\mathcal L$ a bounded set of affine functionals
nonnegative on $X$. There exists a spectrahedral shadow $L$ with
\begin{equation}\label{eq:between}
 X\subseteq L\subseteq\{Y:f(Y)\ge0\ \text{for all }f\in\mathcal L\}
\end{equation}
if and only if the finite submatrices of
$(f(x))_{x\in X, f\in\mathcal L}$ have uniformly bounded positive
semidefinite rank.
\end{prop}

\begin{proof}
Given a lift of order $r$, first reduce to the strictly feasible
representation in Lemma~\ref{lem:dual}. Choose one preimage $Z_x$
for each $x$, and one certificate $(c_f,D_f)$ for each $f$.
The factors $Z_x\oplus[1]$ and $D_f\oplus[c_f]$ work in order
at most $r+1$.

Conversely suppose all finite submatrices admit factorizations of
order $r$. Take a common upper bound for the entries. By
Lemma~\ref{lem:normalize}, for each row and column the possible
factors can be restricted to fixed compact sets of positive
semidefinite matrices with bounded trace. In the product of
these compact sets, each equation
\[
 f(x)=\tr(A_x B_f)
\]
defines a closed subset. Every finite collection of the equations
is satisfiable by factoring the finite submatrix on the indices
involved. Compactness of the product gives factors for the whole
array. No continuity of these choices is required.

Fix the column factors and form the set
\[
 L=\{Y: \exists Z\succeq0,\ f(Y)=\tr(ZB_f)
                    \text{ for every } f\in\mathcal L\}.
\]
The equations are affine in $(Y,Z)$. Their left sides minus their
right sides span a finite-dimensional space of affine functions,
so a finite subcollection has the same zero set. Thus $L$ has a
lift, with any free variables represented as differences of
nonnegative variables. The row factors witness $X\subseteq L$,
and nonnegativity of the trace pairing on the positive semidefinite
cone gives the other inclusion.
\end{proof}

\subsection{Matrices from a small neighborhood}

\begin{thm}\label{th:finite}
Let $\Omega$ be any nonempty open subset of $K_3(\F)$, and take
$\mathcal L_\eta$ as in Remark~\ref{rem:smaller}. For every
positive integer $r$ there are finite lists $U_i\in\Omega$ and
$f_j\in\mathcal L_\eta$ for which the matrix
\[
 M_{ij}=f_j(J(U_i))
\]
has strictly positive entries and real positive semidefinite rank
greater than $r$. Its ordinary rank is at most $35$ for $\F=\R$
and at most $65$ for $\F=\C$.
\end{thm}

\begin{proof}
The family of functionals is bounded because $t$ stays bounded
and the changes of coordinates are isometries. By
Remark~\ref{rem:smaller} the sandwich \eqref{eq:between} is
impossible for $X=J(\Omega)$. Proposition~\ref{prop:finite}
therefore gives a finite matrix of rank greater than $r$ in the
positive semidefinite sense. The entries are strictly positive by
the strict estimate in the proof of Proposition~\ref{prop:valid}.

For the real case each orthogonal matrix has the same Choi
coordinates as a rotation, which has entries quadratic in a unit
quaternion. Every column is therefore an evaluation of a
homogeneous quartic in four real variables, using $\|q\|^4$ for
the constant. Their vector space has dimension
$\binom{7}{3}=35$. For complex matrices, use \eqref{eq:su}.
The action on the eight-dimensional real space $\su(3)$ has
$64$ real entries. The columns are evaluations of affine
functions of these entries, proving the bound $65$.
\end{proof}

The two finite lists can even be chosen from prescribed dense
subsets of the respective parameter sets. Indeed the condition
that the positive semidefinite rank be greater than $r$ is open
relative to nonnegative matrices by Lemma~\ref{lem:normalize}.
There are only finitely many entries and each varies continuously
in the point and the affine functional. These observations
give existence without an estimate for the number of rows or
columns.

\subsection{A dual formulation for quadratic optimization}

The patch obstruction can also be read as an obstruction to a
uniform certificate for lower bounds on quadratic objectives. Write
$\mathcal H$ for the real space of symmetric or Hermitian matrices
on $\F^n\otimes\F^n$, according to the field. For $H\in\mathcal H$
define
\[
 m(H)=\min_{U\in K_n(\F)} \vecop(U)^*H\vecop(U),
 \qquad
 \mathcal P_n(\F)=\{H\in\mathcal H:m(H)\ge0\}.
\]
These quadratic forms are evaluated only on vectorized unitaries
or orthogonal matrices. Nonnegativity there can hold for indefinite
$H$. For instance, if $e$ is the first coordinate vector and
$E=ee^*$, then $I-nE\otimes E$ has this property for $n\ge2$,
since its value is $n(1-|U_{11}|^2)$.

\begin{cor}\label{cor:quad}
Each of the sets
\[
 \mathcal P_n(\F),\qquad
 \{(H,\beta)\in\mathcal H\times\R: \beta\le m(H)\}
\]
has a finite semidefinite lift exactly for $n\le2$.
\end{cor}

\begin{proof}
The second set is the inverse image of the first under the
linear map $(H,\beta)\mapsto H-\beta I/n$, because $\tr J(U)=n$.
Conversely $\beta=0$ gives the first as a section of the second.
Affine inverse images preserve liftability by adding variables
and linear equations. Thus it suffices to consider the first.

Write $K$ for the channel body in Choi coordinates. Its trace is
constantly $n$, so its conical hull is closed. In fact, in a
convergent sequence $a_jY_j$ with $Y_j\in K$ and $a_j\ge0$ the
multipliers converge by taking traces, and compactness supplies
a convergent subsequence of the $Y_j$. With the real trace
pairing the dual cone of $\cone K$ is exactly $\mathcal P_n(\F)$.
Consequently
\[
 K=\{Y: \tr Y=n,\ \tr(HY)\ge0
                  \text{ for every }H\in\mathcal P_n(\F)\}
\]
by the bipolar theorem. A lift of either $K$ or $\mathcal P_n(\F)$
thus gives a lift of the other by restriction of the cone of affine
functionals in Lemma~\ref{lem:dual}. Apply Theorem~\ref{th:main}.
\end{proof}

This statement quantifies over the objective coefficients and the
bound together. For an individual fixed $H$ the admissible
values of $\beta$ form a half-line. The result excludes encoding
all such half-lines by one finite system affine in $(H,\beta)$
and auxiliary variables when $n\ge3$. It places no restriction
on a procedure that changes the system nonlinearly with the
objective. This distinction is also relevant to the variable-size
detection problem of \cite{LW}.

\subsection{Approximation at bounded order}

Equip the ambient space with a Euclidean norm and nonempty compact
sets with the corresponding Hausdorff distance $d_H$. In this
metric the finite obstruction has a useful stability consequence.

\begin{cor}\label{cor:haus}
If a nonempty compact convex set $K$ has no finite semidefinite
lift, then for every positive integer $r$ there exists
$\delta(K,r)>0$ such that
\[
 d_H(K,L)\ge\delta(K,r)
\]
for every nonempty compact convex set $L$ of lift order at most
$r$ in the same space.
\end{cor}

\begin{proof}
Take $X=K$ and let $\mathcal L$ consist of affine functionals
nonnegative on $K$ with coefficient norm at most one, including
the constant coefficient in the norm. Separation and rescaling
show that the right side of \eqref{eq:between} is $K$ itself.
By Proposition~\ref{prop:finite} some finite matrix
$(f_j(x_i))$ has positive semidefinite rank greater than $r+1$.
By Lemma~\ref{lem:normalize} its distance in maximum entry norm
to the set of matrices of positive semidefinite rank at most
$r+1$ is some $\rho>0$.

Let $h=d_H(K,L)$. Choose $y_i\in L$ with $\|x_i-y_i\|\le h$.
Each $f_j$ is $1$-Lipschitz and every point of $L$ is within $h$
of $K$, so $f_j+h$ is nonnegative on $L$. Lemma~\ref{lem:dual}
as in the forward implication of Proposition~\ref{prop:finite}
gives a factorization of order at most $r+1$ for
$(f_j(y_i)+h)$. Each of its entries differs from the corresponding
$f_j(x_i)$ by at most $2h$. Thus $\rho/2$ works.
\end{proof}

In particular, in every infinite-order case of
Theorems~\ref{th:main} and \ref{th:adj}, the orders of any
convergent sequence of compact semidefinite approximations tend
to infinity. Inner and outer approximations are both covered.
The argument gives no rate as the requested accuracy varies.
The obstruction concerns the order of a single matrix after
assembling all blocks. It does not bound from below the largest
block when the number of blocks is allowed to grow.

\end{document}